\documentclass[11pt]{article}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exact threshold decision lists computing inner product need cubic size},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\IP}{\mathrm{IP}}
\newcommand{\mc}{\operatorname{mc}}
\newcommand{\gt}{\gamma_2}
\newcommand{\one}{\mathbf{1}}
\title{Exact threshold decision lists computing inner product need cubic size}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
An exact threshold decision list asks, in a fixed order, questions ``is $\langle w,z\rangle=t$?'' with arbitrary real $w$ and $t$, and outputs the label of the first question whose answer is the one it waits for, or a default label if there is none. We prove that every such list computing the inner product modulo $2$ of two $N$-bit strings has $\Omega(N^3)$ questions. The proof shows that a decision list of $k$ tests of the form ``is $\alpha(x)=\beta(y)$?'' has margin complexity $2^{O(k^{1/3})}$ (the least factorization norm of a matrix with the list's signs and entries of absolute value at least $1$), via Chebyshev polynomials, while the inner product matrix has margin complexity $2^{N/2}$. This is tight up to the constant in the exponent (for every $k\ge48$ some list of $k$ such tests has margin complexity $2^{\Omega(k^{1/3})}$), so a lower bound on the length of such lists that is a nondecreasing function of margin complexity alone is at most cubic in its logarithm. Decision trees of exact threshold queries computing it need $\Omega(N^3/\log^2N)$ leaves; we also give lists with $5^{\lceil N/3\rceil}-1$ questions.
\end{abstract}

\section{Introduction}

We prove a cubic lower bound on the length of exact threshold decision lists computing the inner product modulo $2$; the best earlier lower bound we know of for this function is linear in $N$ (see below). Write $X=Y=\{0,1\}^N$, $z=(x,y)\in X\times Y$, and $\IP_N(x,y)=\sum_{i=1}^Nx_iy_i \bmod 2$. An \emph{exact threshold query} on $\{0,1\}^{2N}$ is a function $q(z)=[\langle w,z\rangle=t]$ with $w\in\R^{2N}$ and $t\in\R$; here $[P]$ is $1$ if $P$ holds and $0$ otherwise. A \emph{decision list} of length $k$ is a sequence of queries $q_1,\dots,q_k$ with firing values $a_1,\dots,a_k\in\{0,1\}$ and output bits $b_1,\dots,b_{k+1}$; on input $z$ it outputs $b_i$ for the least $i$ with $q_i(z)=a_i$, and $b_{k+1}$ if there is no such $i$. An \emph{exact threshold decision list} (ELDL, for exact linear decision list) is a decision list all of whose queries are exact threshold queries. For example, with $z=(x_1,x_2,y_1,y_2)$, the list that asks $x_1-2x_2+y_1+3y_2=2$ and then $x_1-2x_2-3y_1-2y_2=-4$, each query firing on equality with output $1$, and has default $0$, computes $\IP_2$; each query holds on three of the six inputs with $\IP_2=1$ and on no other input. Allowing $a_i=0$ (a query that fires on inequality) changes the length by at most a factor polynomial in $N$~\cite[Lemma~12]{PP25}; our bounds allow both firing values.

Polynomial-length ELDLs are contained in the class of depth-two threshold circuits LTF$\circ$LTF (a threshold gate applied to threshold gates)~\cite[Remark~4]{DPR24}, and Podolskii and Prior describe strong lower bounds against ELDLs for an explicit function as a natural intermediate step toward lower bounds for LTF$\circ$LTF~\cite[Section~1]{PP26}. Dahiya, Vignesh~K, Mahajan and Sreenivasaiah show that ELDLs of polynomial length compute the same functions as polynomial-length decision lists whose queries are conjunctions of $r$ threshold gates, for any fixed $r\ge2$~\cite[Theorem~2]{DMS23}, and call ELDL a frontier class within LTF$\circ$LTF for which no lower bounds were known~\cite{DMS23}. For decision lists of ordinary threshold gates $[\langle w,z\rangle\ge t]$, a function with no monochromatic rectangle (a set $A\times B$ on which it is constant) of measure above $\omega$ under a product distribution needs length at least $1/\sqrt\omega$~\cite[Lemma~17]{CMMS19}, where the length counts the default as an item, so $\IP_N$ needs $2^{N/2}-1$ queries. Podolskii and Prior observe that neither the monochromatic rectangle method nor sign rank (the least rank of a real matrix with a given sign pattern) can give strong lower bounds against ELDLs~\cite[Section~1]{PP26}; they prove lower bounds for ELDLs whose output changes a bounded number of times along the list (bounded alternation depth), and for $\IP_N$ at unrestricted depth their bound is linear in $N$~\cite[Corollary~41, Remark~42]{PP26}. Superpolynomial lower bounds for ELDLs computing an explicit function are open~\cite[Remark~4]{DPR24}.

This note proves a cubic lower bound for $\IP_N$ (Theorem~\ref{thm:main}); the upper bound we give is exponential, $5^{\lceil N/3\rceil}-1$ (Proposition~\ref{prop:upper}), and the true value lies between the two. The proof bounds the margin complexity of decision lists, and Theorem~\ref{thm:sharp} shows that a lower bound on the length of a list of blocky queries given by a nondecreasing function of margin complexity alone cannot go beyond cubic order in its logarithm (Corollary~\ref{cor:cap}).

\begin{theorem}\label{thm:main}
For every $N\ge16$, every exact threshold decision list computing $\IP_N$ has at least $((N-16)/28)^3$ queries. In particular it has at least $N^3/(2\cdot10^5)$ queries for every $N\ge32$.
\end{theorem}

\paragraph{Scope.} The bound holds for every $N\ge16$, for real weights and thresholds of any size, and for each query firing on equality or on inequality; it holds more generally for decision lists of \emph{equality queries} $[\alpha(x)=\beta(y)]$ with arbitrary maps $\alpha,\beta$ (Section~\ref{sec:prelim}). The constants are not optimized: the bound $((N-16)/28)^3$ exceeds $N$ for every $N\ge172$ and is below $N$ for every $16\le N\le171$. The theorem is a polynomial lower bound; it does not give a superpolynomial lower bound for ELDLs, and it says nothing about depth-two threshold circuits in general. Theorem~\ref{thm:sharp} and Corollary~\ref{cor:cap} show that a lower bound that holds for every function and every list length and is a nondecreasing function of margin complexity alone cannot go beyond cubic order in $\log\mc$.

The theorem follows from a bound on margin complexity. For a real matrix $G$ on $X\times Y$ (nonempty finite sets), the factorization norm $\gt(G)$ is the least product $r\cdot c$ over ways of writing $G[x,y]=\langle u_x,v_y\rangle$ with vectors $\|u_x\|\le r$ and $\|v_y\|\le c$ (Section~\ref{sec:prelim}). For a sign matrix $F$ on $X\times Y$, $\mc(F)$ is the least $\gt(G)$ of a real matrix $G$ with $F[x,y]G[x,y]\ge1$ for all entries; this is the margin complexity of $F$ (see~\cite[(1.2)]{LS09}). A set $E\subseteq X\times Y$ is \emph{blocky} if $E=\bigcup_vA_v\times B_v$ with the $A_v\subseteq X$ pairwise disjoint and the $B_v\subseteq Y$ pairwise disjoint. Every exact threshold query is the indicator of a blocky set (Section~\ref{sec:prelim}; see also~\cite[Lemma~13]{PP26}). For example, for $N=1$ the query $[x_1+y_1=1]$ is the blocky set $\{0\}\times\{1\}\cup\{1\}\times\{0\}$. The indicator of a blocky set has $\gt\le1$ (Lemma~\ref{lem:gamma}).

\begin{theorem}\label{thm:margin}
Let $F:X\times Y\to\{\pm1\}$ be computed by a decision list of $k\ge1$ queries $q_1,\dots,q_k:X\times Y\to\{0,1\}$ with $\gt(q_i)\le\Gamma$ for every $i$, where $\Gamma\ge1$. Then for every integer $m\ge2$,
\[
\log_2\mc(F)\ \le\ \frac{7.14\,k}{m^2}+\lambda m,\qquad \lambda=5.25+2\log_2(1+\Gamma).
\]
If every query is the indicator of a blocky set, then $\log_2\mc(F)\le 14k^{1/3}+8$.
\end{theorem}

For blocky queries one can take $\Gamma=1$, so $\lambda=7.25$; the last bound comes from $m=\lceil5k^{1/3}/4\rceil$. The constants $7.14$ and $5.25$ are $\tfrac92\log_23=7.1323\ldots$ and $2\log_2(3+\sqrt{10})=5.2469\ldots$ rounded up; the constants $14$, $28$ and $2\cdot10^5$ come from the estimates of Lemma~\ref{lem:poly} and are not optimized.

Theorem~\ref{thm:main} follows because $\mc((-1)^{\IP_N})\ge2^{N/2}$. The exponent $1/3$ in the bound $14k^{1/3}+8$ of Theorem~\ref{thm:margin} cannot be improved (Theorem~\ref{thm:sharp}, for $k\ge48$), as the following list shows: it outputs the parity of the position of the last coordinate where $x$ and $y$ both have a $1$. For $k\ge1$ let
\[
f_k(x,y)=\big(\max\{i\le k:\ x_i=y_i=1\}\big)\bmod2,\qquad x,y\in\{0,1\}^k,
\]
with $f_k=0$ when no such $i$ exists. The list that asks $[x_i+y_i=2]$ for $i=k,k-1,\dots,1$ in turn, firing on equality with output $i\bmod2$, and has default $0$, computes $f_k$ with $k$ exact threshold queries; the same list of conjunctions $x_i\wedge y_i$ appears in the proof of Theorem~31 of~\cite{CMMS19}.

\begin{theorem}\label{thm:sharp}
For every $k\ge48$, with $d=\lfloor(k/48)^{1/3}\rfloor$, $\mc((-1)^{f_k})\ge2^{d/2}/2.21$. Hence, for every $k\ge48$, the supremum of $\log_2\mc(F)$ over all $F$ computed by decision lists of $k$ blocky queries lies between $\lfloor(k/48)^{1/3}\rfloor/2-\log_22.21$ and $14k^{1/3}+8$.
\end{theorem}

\begin{corollary}\label{cor:cap}
Let $\Phi:[1,\infty)\to\R$ be nondecreasing, and suppose that for every $k\ge1$ every $F$ computed by a decision list of $k$ blocky queries satisfies $k\ge\Phi(\mc(F))$. Then $\Phi(W)\le48\,(2\log_2(2.21W)+1)^3$ for every $W\ge1$.
\end{corollary}

In words: if a lower bound on the length of a list of blocky queries is a nondecreasing function of margin complexity alone, then that function grows at most like $(\log W)^3$. So a lower bound on list length that depends only on margin complexity, such as Theorem~\ref{thm:main}'s, has at most cubic growth in $\log\mc$. Proposition~\ref{prop:witness}(a) gives the same cap, by the same argument, for a lower bound valid for every $F$ and $k$ that is a nondecreasing function of the reciprocal of the least, over distributions $\pi$, of the largest bias $|\sum_{z\in E}\pi(z)F(z)|$ over blocky sets $E$. The corollary is about bounds that are uniform in $F$; it says nothing about the least length of a list for a particular function, and for functions of small margin complexity the method gives at most a polylogarithmic lower bound (Remark~\ref{rem:majxor}).

Two consequences concern richer queries. An \emph{$r$-decision list} of exact threshold queries is a decision list whose items are conjunctions of at most $r$ literals, each an exact threshold query or its negation, each item firing when its conjunction holds. A decision tree of exact threshold queries has an exact threshold query at each internal node and a bit at each leaf; its rank is defined in Section~\ref{sec:trees}.

\begin{theorem}\label{thm:trees}
\begin{enumerate}[(a)]
\item For every $r\ge1$ and every $N\ge16r+52$, every $r$-decision list of exact threshold queries computing $\IP_N$ has at least $N^3/(1832\,(2r+6.42)^2)$ items.
\item For every $N\ge512$, every decision tree of exact threshold queries computing $\IP_N$ has at least $1+N^3/(1832\,(6\log_2N+6.42)^2)$ leaves.
\end{enumerate}
\end{theorem}

On the constructive side:

\begin{proposition}\label{prop:upper}
For every $N\ge1$, $\IP_N$ is computed by an exact threshold decision list with $5^{\lceil N/3\rceil}-1\le2^{0.774N+1.55}$ queries, each firing on equality and with integer weights.
\end{proposition}

So the least length of an ELDL for $\IP_N$ lies between $N^3/(2\cdot10^5)$ (for $N\ge32$) and $5^{\lceil N/3\rceil}-1$.

\paragraph{Idea of the proof.} A decision list over Boolean variables $v_1,\dots,v_k$ has a real polynomial $P$ of degree at most $2m-1$ with $L(v)P(v)\ge1$ on $\{0,1\}^k$ and coefficient weight $2^{O(k/m^2+m)}$ (Lemma~\ref{lem:poly}). Substituting the query indicators for the $v_i$ turns $P$ into a matrix $G$ with $F[x,y]G[x,y]\ge1$ for all entries. For queries firing on equality every monomial becomes an intersection of blocky sets, which is blocky and has factorization norm at most $1$ (a query firing on inequality gives a factor $J-\one_E$ of norm at most $2$). So $\gt(G)$ is at most the weight of $P$ times $2^{2m-1}$, and $m\approx k^{1/3}$ gives Theorem~\ref{thm:margin}.

\paragraph{Credit.} Lemma~\ref{lem:poly} follows the block construction of Klivans and Servedio~\cite{KS06}, who use Chebyshev polynomials; with integer coefficients, decision lists of length $k$ have polynomial threshold functions of degree $\tilde O(k^{1/3})$ and weight $2^{\tilde O(k^{1/3})}$~\cite[Theorem~3]{KS06}, and of degree $D$ and weight $2^{O(k/D^2)}$ for every $D=O((k/\log k)^{1/3})$~\cite{PP22}. The identity for margin complexity and the calculus of $\gt$ that we use are in~\cite{LS09} and the works cited there. The function $f_k$ is from Buhrman, Vereshchagin and de Wolf, who prove that its PP communication complexity is $\Omega(k^{1/3})$~\cite[Section~3]{BVW07}, which gives $\mc((-1)^{f_k})=2^{\Omega(k^{1/3})}$; our proof of the explicit form (Appendix~\ref{app:sharp}) uses their block-doubling argument together with Sherstov's pattern matrices~\cite{She09}. The conversion of rank-$r$ trees into $r$-decision lists is Blum's~\cite{Blu92} (see~\cite[Proposition~3]{DMS23}).

To our knowledge, the bounds of Theorems~\ref{thm:main} and~\ref{thm:trees}, the upper bound of Theorem~\ref{thm:margin}, and Proposition~\ref{prop:upper} are new.

\section{Preliminaries}\label{sec:prelim}

Matrices are real and indexed by $X\times Y$; $J$ is the all-ones matrix, $\|M\|$ the operator norm, $A\circ B$ the entrywise product and $\langle G,M\rangle=\sum_{x,y}G[x,y]M[x,y]$. A set $E\subseteq X\times Y$ is identified with its indicator matrix $\one_E$.

\paragraph{Blocky sets.} If $E=\bigcup_vA_v\times B_v$ and $E'=\bigcup_uA'_u\times B'_u$ are blocky, so is $E\cap E'=\bigcup_{v,u}(A_v\cap A'_u)\times(B_v\cap B'_u)$, and $X\times Y$ is blocky. An \emph{equality query} is $E=\{(x,y):\alpha(x)=\beta(y)\}$ for maps $\alpha:X\to\Lambda$, $\beta:Y\to\Lambda$; it is blocky, with $A_v=\alpha^{-1}(v)$ and $B_v=\beta^{-1}(v)$. An exact threshold query $[\langle w,z\rangle=t]$ is an equality query: write $\langle w,z\rangle=\langle w',x\rangle+\langle w'',y\rangle$ and take $\alpha(x)=\langle w',x\rangle$, $\beta(y)=t-\langle w'',y\rangle$.

\paragraph{The factorization norm.} $\gt(A)$ is the infimum of $r\cdot c$ over factorizations $A[x,y]=\langle u_x,v_y\rangle$ with vectors $u_x,v_y$ in some $\R^D$, $\|u_x\|\le r$ for all $x$ and $\|v_y\|\le c$ for all $y$.

\begin{lemma}\label{lem:gamma}
For all matrices $A,A',G,M$ on $X\times Y$ and every blocky $E$:
\begin{enumerate}[(i)]
\item $\gt(A+A')\le\gt(A)+\gt(A')$ and $\gt(sA)=|s|\gt(A)$ for real $s$;
\item $\gt(A\circ A')\le\gt(A)\gt(A')$;
\item $\gt(\one_E)\le1$; in particular $\gt(J)\le1$, and $\gt(J-A)\le1+\gt(A)$;
\item $|A[x,y]|\le\gt(A)$ for every entry;
\item $|\langle G,M\rangle|\le\gt(G)\,\|M\|\sqrt{|X||Y|}$; in particular $|\sum_{(x,y)\in E}M[x,y]|\le\|M\|\sqrt{|X||Y|}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Rescale factorizations of $A$ and $A'$ (or take $u_x=v_y=0$ if $A=0$, and likewise for $A'$) so that $\|u_x\|^2\le\gt(A)+\epsilon$ and $\|v_y\|^2\le\gt(A)+\epsilon$, and likewise $\|u'_x\|^2,\|v'_y\|^2\le\gt(A')+\epsilon$, and concatenate: $A+A'$ has the factorization $(u_x,u'_x)$, $(v_y,v'_y)$ with squared norms at most $\gt(A)+\gt(A')+2\epsilon$; let $\epsilon\to0$. Homogeneity is clear. (ii) Use $u_x\otimes u'_x$ and $v_y\otimes v'_y$. (iii) With $E=\bigcup_vA_v\times B_v$, put $u_x=e_v$ if $x\in A_v$ and $u_x=0$ if $x$ is in no $A_v$, and similarly $v_y$; then $\langle u_x,v_y\rangle=\one_E[x,y]$, and all norms are at most $1$. $J=\one_{X\times Y}$, and the last claim follows by~(i). (iv) $|\langle u_x,v_y\rangle|\le\|u_x\|\|v_y\|$. (v) Let $U$ have rows $u_x$ and $V$ rows $v_y$, with columns $U^{(j)},V^{(j)}$. Then $\langle G,M\rangle=\sum_j U^{(j)\top}MV^{(j)}$, so
\[
|\langle G,M\rangle|\le\|M\|\sum_j\|U^{(j)}\|\|V^{(j)}\|\le\|M\|\Big(\sum_x\|u_x\|^2\Big)^{1/2}\Big(\sum_y\|v_y\|^2\Big)^{1/2}\le\|M\|\sqrt{|X|}\,r\sqrt{|Y|}\,c .
\]
Take the infimum over factorizations, and use~(iii) for $G=\one_E$.
\end{proof}

For $F:X\times Y\to\{\pm1\}$ let $\mc(F)=\inf\{\gt(G):\ F[x,y]G[x,y]\ge1\text{ for all }x,y\}$.

\begin{lemma}\label{lem:lower}
For every $F:X\times Y\to\{\pm1\}$, $\mc(F)\ge\sqrt{|X||Y|}/\|F\|$. In particular $\mc((-1)^{\IP_N})\ge2^{N/2}$.
\end{lemma}

\begin{proof}
If $F\circ G\ge1$ entrywise, then $|X||Y|\le\langle G,F\rangle\le\gt(G)\|F\|\sqrt{|X||Y|}$ by Lemma~\ref{lem:gamma}(v). The matrix $H_N=[(-1)^{\IP_N(x,y)}]$ satisfies $H_NH_N^\top=2^NI$, so $\|H_N\|=2^{N/2}$, while $\sqrt{|X||Y|}=2^N$.
\end{proof}

\section{The polynomial and the margin bound}

\paragraph{Outline.} Lemma~\ref{lem:poly} writes the output of any decision list of $k$ Boolean tests as the sign of a real polynomial in the tests with margin $1$, degree at most $2m-1$ and coefficient sum $2^{O(k/m^2+m)}$. Substituting the query matrices into this polynomial and using the norm rules of Lemma~\ref{lem:gamma} gives Theorem~\ref{thm:margin}; with Lemma~\ref{lem:lower}, which says that $\IP_N$ has margin complexity at least $2^{N/2}$, this gives Theorem~\ref{thm:main} and Corollary~\ref{cor:gamma}. Section~\ref{sec:limits} and Appendix~\ref{app:sharp} show that the bound on margin complexity is tight up to the constant in the exponent.

Let $L$ be a decision list over Boolean variables $v_1,\dots,v_k$ in which item $i$ fires when $v_i=1$ and outputs $\sigma_i\in\{\pm1\}$, with default $\sigma_{k+1}$; write $L(v)\in\{\pm1\}$ for its output. For a multilinear polynomial $P(v)=\sum_{I\subseteq[k]}c_I\prod_{i\in I}v_i$ let $\|P\|_1=\sum_I|c_I|$.

For an integer $m\ge2$ let $T_m$ be the Chebyshev polynomial ($T_m(\cos\theta)=\cos m\theta$) and
\[
R_m(\zeta)=\frac{1-T_m(1-2\zeta)}{2m^2\zeta},
\]
a polynomial of degree $m-1$ in $\zeta$ with $R_m(0)=1$ (the numerator vanishes at $\zeta=0$ and its derivative there is $2T_m'(1)=2m^2$). Put $h=\lfloor m^2/4\rfloor$ and $B=\lceil k/h\rceil$, split $[k]$ into consecutive blocks $1,\dots,B$ of length $h$ (the last may be shorter), and for $i$ in block $e$ let $S_i=\sum_{j<i,\ j\text{ in block }e}v_j$. Define
\[
P(v)=\sigma_{k+1}+\sum_{e=1}^{B}3^{B+1-e}\sum_{i\in\text{block }e}\sigma_iv_i\,R_m(S_i/h)^2 ,
\]
reduced to a multilinear polynomial by $v_j^2=v_j$.

\paragraph{Why $P$ works.} Item $i$ contributes only when $v_i=1$. Within a block, the first item with $v_i=1$ has $S_i=0$ and contributes its output $\sigma_i$ with factor $R_m(0)^2=1$; every later item with $v_i=1$ in the same block has $S_i\ge1$, and the Chebyshev factor $R_m(S_i/h)^2$ is at most $1/(16S_i^2)$, so all of them together change the block's sum by less than $1/8$. Each block therefore votes with the sign of its first firing item, and the weights $3^{B+1-e}$ make the earliest block with a firing item outweigh all later blocks together; that block contains the first item of $L$ that fires. For $m=2$ we have $h=1$, every block is a single item, $S_i=0$, and $P$ is the sign representation $\sigma_{k+1}+\sum_i3^{k+1-i}\sigma_iv_i$ of degree $1$, whose largest coefficient is $3^k$; larger $m$ gives no more blocks, hence no larger a factor $3^B$ in the weight bound of Lemma~\ref{lem:poly}, at the price of higher degree.

\begin{lemma}\label{lem:poly}
For every $v\in\{0,1\}^k$, $L(v)P(v)\ge1$. The degree of $P$ is at most $2m-1$, and $\|P\|_1\le\frac{3}{8m^2}\,3^B\,(3+\sqrt{10})^{2m}$.
\end{lemma}

The proof is in Appendix~\ref{app:poly}. The polynomial has real coefficients; we never round it to integers, and this is where the logarithmic factors of the integer constructions are saved.

\begin{proof}[Proof of Theorem~\ref{thm:margin}]
Let the list for $F$ have queries $q_i$, firing values $a_i$ and outputs $\sigma_i\in\{\pm1\}$. Put $\ell_i=q_i$ if $a_i=1$ and $\ell_i=J-q_i$ if $a_i=0$, so that query $i$ fires at $z$ exactly when $\ell_i(z)=1$, and $\gt(\ell_i)\le1+\Gamma$ by Lemma~\ref{lem:gamma}(iii). Then $F(z)=L(\ell_1(z),\dots,\ell_k(z))$. Let $P=\sum_Ic_I\prod_{i\in I}v_i$ be the polynomial of Lemma~\ref{lem:poly} and
\[
G=\sum_{I}c_I\ \mathop{\circ}_{i\in I}\ell_i \qquad(\text{the empty product is }J).
\]
Then $G[z]=P(\ell_1(z),\dots,\ell_k(z))$, so $F\circ G\ge1$ entrywise, and by Lemma~\ref{lem:gamma}(i)--(iii), $\gt(G)\le\|P\|_1(1+\Gamma)^{2m-1}$. (If every $q_i$ is blocky and every $a_i=1$, each product $\circ_{i\in I}q_i$ is the indicator of an intersection of blocky sets, so even $\gt(G)\le\|P\|_1$; the bounds below do not use this. For blocky queries with either firing value they use $\Gamma=1$, so $\gt(\ell_i)\le2$.)

Now we bound $\log_2\|P\|_1$ using Lemma~\ref{lem:poly}. First, $h\ge2m^2/9$ for every $m\ge2$: for even $m$, $h=m^2/4$; for odd $m\ge3$, $h=(m^2-1)/4$, and $(m^2-1)/4\ge2m^2/9$ because $m^2\ge9$ (with equality at $m=3$). Hence $B=\lceil k/h\rceil\le k/h+1\le9k/(2m^2)+1$, and $B\log_23\le\tfrac92\log_23\cdot k/m^2+\log_23$ with $\tfrac92\log_23<7.14$. Second, $2\log_2(3+\sqrt{10})<5.25$. So, with $\log_23+\log_2(3/8)=\log_2(9/8)$,
\begin{align*}
\log_2\mc(F)\le\log_2\gt(G)&\le \frac{7.14\,k}{m^2}+5.25\,m+(2m-1)\log_2(1+\Gamma)+\log_2\tfrac98-2\log_2m\\
&\le\frac{7.14\,k}{m^2}+\lambda m ,
\end{align*}
since $\log_2(9/8)-2\log_2m-\log_2(1+\Gamma)\le0.17-2-1<0$ for $m\ge2$ and $\Gamma\ge1$.
For blocky queries $\Gamma=1$ and $\lambda=7.25$. For $k\ge1$ take $m=\lceil5k^{1/3}/4\rceil$, which is at least $2$, so $5k^{1/3}/4\le m<5k^{1/3}/4+1$ and $7.14k/m^2+7.25m\le(16\cdot7.14/25)k^{1/3}+(5\cdot7.25/4)k^{1/3}+7.25<13.64k^{1/3}+7.25\le14k^{1/3}+8$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
An ELDL of length $k$ computing $\IP_N$ is a decision list of $k$ blocky queries computing $F=(-1)^{\IP_N}$, with outputs $\sigma_i=(-1)^{b_i}$. If $k=0$ the list is constant, and $\mc(F)=1<2^{N/2}$ for a constant $F$, which contradicts Lemma~\ref{lem:lower}. If $k\ge1$, Lemma~\ref{lem:lower} and Theorem~\ref{thm:margin} give $N/2\le14k^{1/3}+8$, that is $k\ge((N-16)/28)^3$ for $N\ge16$. For $N\ge32$, $N-16\ge N/2$, so $k\ge(N/56)^3=N^3/175616\ge N^3/(2\cdot10^5)$.
\end{proof}

The same proof applies to other targets. With $L_F=\log_2(\sqrt{|X||Y|}/\|F\|)$, every decision list of $k\ge1$ blocky queries computing $F$ has $14k^{1/3}+8\ge L_F$. For example, $F(x,y)=(-1)^{\langle x,Ay\rangle}$ with $A$ invertible over $\mathbb F_2$ has $\|F\|=2^{N/2}$ (its columns are those of $H_N$, permuted), so the bound of Theorem~\ref{thm:main} holds for it as well. For queries of larger factorization norm:

\begin{corollary}\label{cor:gamma}
In the setting of Theorem~\ref{thm:margin}, let $L_F=\log_2(\sqrt{|X||Y|}/\|F\|)$. If $L_F>4\lambda$, then $k\ge L_F^3/(229\lambda^2)$. The same holds with $\lambda$ replaced by any $\lambda'\ge\lambda$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:margin} remains true when $\lambda$ is replaced by a larger number, so it suffices to treat $\lambda$ itself. Since $L_F>0$, $F$ is not constant, so $k\ge1$. Take $m=\lceil L_F/(4\lambda)\rceil\ge2$. Then $\lambda m<L_F/4+\lambda<L_F/2$, and Lemma~\ref{lem:lower} with Theorem~\ref{thm:margin} gives $L_F\le7.14k/m^2+\lambda m<7.14k/m^2+L_F/2$, so $7.14k/m^2>L_F/2$ and $k>L_Fm^2/14.28\ge L_F^3/(228.48\lambda^2)\ge L_F^3/(229\lambda^2)$.
\end{proof}

The condition $L_F>4\lambda$, that is $\log_2(1+\Gamma)<L_F/8-2.625$, cannot be dropped entirely: the single query $q=(J-H_N)/2$, which is the indicator of the set where $\IP_N=1$ (not a blocky set for $N\ge2$), computes $\IP_N$ on its own (fire on $1$ with output $1$, default $0$), and $\gt(q)\le(1+2^{N/2})/2$ (Lemma~\ref{lem:gamma}(i),(iii) and $\gt(H_N)\le2^{N/2}$, from the factorization with rows of $H_N/2^{N/4}$ and the standard basis scaled by $2^{N/4}$).

\section{Limits of the method}\label{sec:limits}

This section shows why a lower bound that holds for every function and every list length and is a nondecreasing function of margin complexity alone cannot be more than cubic in $\log\mc$ (Theorem~\ref{thm:sharp} and Corollary~\ref{cor:cap}), that it gives almost nothing for a function of small margin complexity (Remark~\ref{rem:majxor}), and why a more direct approach through the inner-product bias of the sets decided by the queries stalls (Proposition~\ref{prop:union}).

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
The first claim is Proposition~\ref{prop:witness}(b) in Appendix~\ref{app:sharp}. The list for $f_k$ has $k$ exact threshold queries, so the supremum of $\log_2\mc$ over $k$-query blocky lists is at least $d/2-\log_22.21$; the upper bound is Theorem~\ref{thm:margin}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cap}]
Given $W\ge1$, let $d=\lceil2\log_2(2.21W)\rceil\ge3$ and $k=48d^3\ge48$, so that $\lfloor(k/48)^{1/3}\rfloor=d$. By Theorem~\ref{thm:sharp}, $\mc((-1)^{f_k})\ge2^{d/2}/2.21\ge W$, and $(-1)^{f_k}$ is computed by a list of $k$ blocky queries. So $\Phi(W)\le\Phi(\mc((-1)^{f_k}))\le k=48d^3\le48(2\log_2(2.21W)+1)^3$.
\end{proof}

\begin{remark}\label{rem:majxor}
For odd $N$, let $F(x,y)=(-1)^{\mathrm{MAJ}_N(x\oplus y)}$, where $\mathrm{MAJ}_N(u)=1$ if and only if more than $N/2$ of the $u_i$ are $1$. Then $F=\operatorname{sign}G$ with $G(x,y)=\sum_{i=1}^N(1-2x_i)(1-2y_i)$, which is the number of agreeing coordinates minus the number of differing ones. $G$ is an odd integer, so $F\circ G=|G|\ge1$, and $\gt(G)\le N$ as a sum of $N$ matrices of rank one with entries $\pm1$. So $\mc(F)\le N$, and any lower bound on the length $k$ of a list of blocky queries computing $F$ obtained by inverting Theorem~\ref{thm:margin} is at most polylogarithmic in $N$: inverting its blocky form $14k^{1/3}+8$ gives no more than $(\max\{0,\log_2N-8\}/14)^3$, and inverting its full form $7.14k/m^2+7.25m$, for the best $m\ge2$, no more than $\max_{m\ge2}m^2\max\{0,\log_2N-7.25m\}/7.14\le(\log_2N)^3/2533$. The same $G$, divided by $N$, is the expected value of $(-1)^{\text{output}}$ for the one-bit public-coin protocol for $\mathrm{MAJ}_N\circ\mathrm{XOR}$ that outputs $x_i\oplus y_i$ for a uniformly random $i$~\cite[Chapter~1]{Man18}.
\end{remark}

Remark~\ref{rem:majxor} gives a natural function whose margin complexity is at most $N$, so the margin method gives almost no lower bound for it, whatever its true list length. Proposition~\ref{prop:union} explains why a more direct approach stalls. Call $\sum_{(x,y)\in D}(-1)^{\IP_N(x,y)}$ the \emph{inner-product bias} of a set $D$. A direct approach to lower bounds would bound the inner-product bias of the set of inputs decided by each query: a blocky set minus the union of the earlier queries' sets. Such bounds fail even when the earlier sets are rectangles:

\begin{proposition}\label{prop:union}
Let $b\ge1$ divide $N$, and let $\mathcal S_b$ be the set of $(x,y)$ with $\IP_b(x^{(j)},y^{(j)})=0$ for every block $j$ of $b$ consecutive coordinates. Then $\IP_N=0$ on $\mathcal S_b$, $|\mathcal S_b|=(2^{2b-1}+2^{b-1})^{N/b}$, and $(X\times Y)\setminus\mathcal S_b$ is a union of $(N/b)(2^b-1)$ rectangles.
\end{proposition}
The proof is in Appendix~\ref{app:other}.

For $b=1$ the complement of $N$ rectangles has $3^N$ entries, all with $\IP_N=0$, while every blocky set has inner-product bias at most $2^{N/2}\cdot2^N$ in absolute value (Lemma~\ref{lem:gamma}(v) with $M=H_N$). So no bound of the form $\mathrm{poly}(q)\cdot2^{1.5N}$ holds for the bias of a blocky set minus a union of $q$ blocky sets.

Wittcop~\cite[abstract]{Wit26} states the same obstruction for unions of rectangles (for every $c>0$ and all large $N$, some union of at most $2^{cN}$ rectangles has inner-product bias $\Omega_c(4^N)$ in absolute value) and reduces exponential ELDL lower bounds for $\IP_N$ to an average-case bound for decision lists of rectangles.

\section{Lists of conjunctions and decision trees}\label{sec:trees}

\begin{proof}[Proof of Theorem~\ref{thm:trees}(a)]
Each item is $\one_{E_1\cap\dots\cap E_p}\circ\prod_{j=1}^{s}(J-\one_{E'_j})$ with blocky $E$'s and $E'$'s and $p+s\le r$. Expanding the product gives a signed sum of $2^s$ indicators of intersections of blocky sets, so $\gt(\text{item})\le2^s\le2^r$ by Lemma~\ref{lem:gamma}. Apply Corollary~\ref{cor:gamma} with $\Gamma=2^r$, firing value $1$, $F=(-1)^{\IP_N}$ and $L_F=N/2$. Since $1+2^r\le\tfrac32\cdot2^r$ for $r\ge1$, $\lambda\le5.25+2r+2\log_2\tfrac32<2r+6.42$; take $\lambda'=2r+6.42$ in Corollary~\ref{cor:gamma}. $N\ge16r+52$ gives $N/2\ge8r+26>4\lambda'$. So the length is at least $(N/2)^3/(229(2r+6.42)^2)=N^3/(1832(2r+6.42)^2)$.
\end{proof}

The \emph{rank} of a decision tree is defined recursively: a leaf has rank $0$, and an internal node whose children have ranks $\rho_1,\rho_2$ has rank $\max(\rho_1,\rho_2)$ if $\rho_1\ne\rho_2$ and $\rho_1+1$ if $\rho_1=\rho_2$.

\begin{lemma}[Blum~\cite{Blu92}]\label{lem:rank}
A decision tree with $S$ leaves and rank $r$ computes the same function as an $r$-decision list of $S-1$ items, each the conjunction of at most $r$ literals that label a root-to-leaf path in a tree obtained from the original one by pruning; and $2^r\le S$.
\end{lemma}

The proof is in Appendix~\ref{app:other}: take a leaf at depth at most $r$, make the conjunction along its path the next item of the list, replace the leaf's parent by the leaf's sibling subtree, and repeat; this pruning never raises the rank. The paths are taken in the successively pruned trees: for the rank-one tree of $\mathrm{AND}(z_1,z_2)$ that tests $z_1$ first, the only path of length at most one in the original tree is $z_1=0$. Theorem~\ref{thm:trees}(b) follows from this lemma and part~(a), since $r\le\log_2S$; the proof is in Appendix~\ref{app:other}.

\section{Lists with true linear forms}\label{sec:upper}

This section proves the upper bound, Proposition~\ref{prop:upper}. Lemma~\ref{lem:gamma} and the proofs above only use that each query is an equality query $[\alpha(x)=\beta(y)]$ with arbitrary maps $\alpha,\beta$. For an upper bound we want queries given by actual linear forms $[\langle w,z\rangle=t]$, and we use two known facts (Hansen and Podolskii~\cite[Propositions~1 and~6]{HP10}), proved in Appendix~\ref{app:other} for completeness.

\begin{lemma}\label{lem:ethr}
\begin{enumerate}[(i)]
\item Every exact threshold set $\{z\in\{0,1\}^n:\langle w,z\rangle=t\}$ with real $w,t$ equals one with integer $w,t$.
\item If $C\subseteq\{0,1\}^n$ and $C'\subseteq\{0,1\}^{n'}$ are exact threshold sets, then $C\times C'\subseteq\{0,1\}^{n+n'}$ is an exact threshold set.
\end{enumerate}
\end{lemma}

The product of two lists then stays an exact threshold list. Let $g$ and $g'$ be functions of disjoint sets of variables with exact threshold decision lists $(E_i,c_i)_{i\le s}$, default $c_{s+1}$, and $(E'_j,c'_j)_{j\le s'}$, default $c'_{s'+1}$, all queries firing on equality. Put $E_{s+1}$ and $E'_{s'+1}$ equal to the whole cube. The list that asks $E_i\times E'_j$ for the pairs $(i,j)\ne(s+1,s'+1)$ in lexicographic order, with output $c_i\oplus c'_j$ and default $c_{s+1}\oplus c'_{s'+1}$, computes $g\oplus g'$. Indeed, if $i^*$ and $j^*$ are the first queries of the two lists that fire at $z$ (or $s+1$, $s'+1$), then every pair that fires at $z$ has $i\ge i^*$ and $j\ge j^*$, so if $(i^*,j^*)\ne(s+1,s'+1)$ it fires and comes first; otherwise no listed pair fires and the list outputs its default $c_{s+1}\oplus c'_{s'+1}$. Its queries are exact threshold sets by Lemma~\ref{lem:ethr}(ii), and it has $(s+1)(s'+1)-1$ queries.

With $z=(x_1,x_2,x_3,y_1,y_2,y_3)$, the four queries
\[
\begin{aligned}
3x_1+x_2+x_3+3y_1+y_2+y_3&=6, & x_1-2x_2-2x_3-5y_1-2y_2-2y_3&=-6,\\
x_1+3x_2+2x_3+y_1+3y_2+5y_3&=7, & 2x_1-x_2+x_3+2y_1-y_2-5y_3&=-2,
\end{aligned}
\]
each fire only on inputs with $\IP_3=1$, and together they fire on all $28$ of them. For instance, $x=y=(1,0,0)$ has $\IP_3=1$, and the first query gives $3+3=6$. So the list of these four queries, each with output $1$, and default $0$ computes $\IP_3$; this can be checked on the $64$ inputs.
The proof of Proposition~\ref{prop:upper} from this list is in Appendix~\ref{app:other}. Amano~\cite[Section~3]{Ama20} uses the same block expansion and closure under conjunction for circuits of a threshold gate over exact threshold gates computing $\IP_N$, with $O(1.682^N)$ gates (compared in Appendix~\ref{app:other}).

\appendix

\section{Proof of the polynomial lemma}\label{app:poly}

\emph{Values of $R_m$.} For $0<\zeta\le1$, $1-2\zeta\in[-1,1)$ and $|T_m|\le1$ there, so $|R_m(\zeta)|\le1/(m^2\zeta)$. For $i$ in block $e$, $S_i$ takes values in $\{0,\dots,h-1\}$, and for $S_i=t\ge1$, $|R_m(t/h)|\le h/(m^2t)\le1/(4t)$ because $h\le m^2/4$.

\emph{Margin.} Fix $v$. In block $e$ let $D_e=\sum_{i\in\text{block }e}\sigma_iv_iR_m(S_i/h)^2$. Only items with $v_i=1$ contribute. The first such item in the block has $S_i=0$ and contributes $\sigma_i$; the later ones have distinct values $S_i=t\ge1$ and contribute at most $\sum_{t\ge1}1/(16t^2)=\pi^2/96<1/8$ in total. So if some $v_i=1$ in block $e$, then $D_e$ has the sign of the first such $\sigma_i$ and $7/8\le|D_e|\le9/8$; otherwise $D_e=0$. If $v=0$, then $P(v)=\sigma_{k+1}=L(v)$. Otherwise let $e^*$ be the first block containing an item with $v_i=1$. The first such item in that block is the first item of $L$ that fires, so $L(v)$ is the sign of $D_{e^*}$. With $w=3^{B+1-e^*}\ge3$ and $\sum_{e>e^*}3^{B+1-e}=(w-3)/2$,
\[
L(v)P(v)\ge\tfrac78w-\tfrac98\cdot\tfrac{w-3}{2}-1=\tfrac{5w}{16}+\tfrac{11}{16}\ge\tfrac{26}{16} .
\]

\emph{Degree.} $R_m(S_i/h)^2$ has degree at most $2(m-1)$ in $v$, and the factor $v_i$ adds one.

\emph{Weight.} For a polynomial $Q$ in one or several variables, let $\|Q\|_1$ be the sum of the absolute values of its coefficients. This is subadditive and submultiplicative. Reducing $v_j^a$ to $v_j$ does not increase it, and if $\|Z\|_1\le1$ then $\|Q(Z)\|_1\le\|Q\|_1$. From $T_0=1$, $T_1(1-2\zeta)=1-2\zeta$ and $T_{j+1}=2(1-2\zeta)T_j-T_{j-1}$ we get $\|T_j(1-2\zeta)\|_1\le c^j$ with $c=3+\sqrt{10}$ by induction: $\|T_0\|_1=1$, $\|T_1(1-2\zeta)\|_1=3\le c$, and $\|T_{j+1}(1-2\zeta)\|_1\le6c^j+c^{j-1}=c^{j+1}$ because $c^2=6c+1$. The numerator $1-T_m(1-2\zeta)$ has no constant term, so $\|R_m\|_1\le(1+c^m)/(2m^2)\le c^m/m^2$. As $\|S_i/h\|_1\le(h-1)/h<1$, each term $\sigma_iv_iR_m(S_i/h)^2$ has weight at most $c^{2m}/m^4$, and each block, of at most $h\le m^2/4$ terms, at most $c^{2m}/(4m^2)$. So
\[
\|P\|_1\le1+\frac{c^{2m}}{4m^2}\cdot\frac{3^{B+1}-3}{2}=1+\frac{3c^{2m}}{8m^2}(3^B-1)\le\frac{3}{8m^2}\,3^B\,c^{2m},
\]
using $3c^{2m}/(8m^2)\ge1$ (it is $3c^4/32>135$ at $m=2$ and increases with $m$, since $c^2(m/(m+1))^2\ge4c^2/9>1$). \qed

\section{The margin complexity of \texorpdfstring{$f_k$}{f\_k}}\label{app:sharp}

Fix an integer $d\ge1$, put $H=6d^2$ and $n=Hd$, and split $[n]$ into $d$ consecutive blocks of length $H$. Let $g:\{0,1\}^n\to\{\pm1\}$ be $g(u)=(-1)^e$, where $e$ is the last block containing a coordinate with $u_i=1$, and $g(0)=1$. \paragraph{Overview.} Lemma~\ref{lem:bias} shows that a low-degree polynomial cannot follow the signs of $g$ with a large margin: walking through the blocks in order, each block can switch the sign of $g$, and Markov's inequality for the derivative (with blocks of length $6d^2$) forces the value of the polynomial to more than double in absolute value at each switch, so after $d$ blocks the margin is at most $2^{-d}$. By linear programming duality this gives a distribution under which $g$ is nearly orthogonal to all low-degree polynomials (Lemma~\ref{lem:dual}). Sherstov's pattern matrix turns this into a matrix of small operator norm (Lemma~\ref{lem:pattern}), and the matrix embeds into $f_k$ (Proposition~\ref{prop:witness}).

For $\phi:\{0,1\}^n\to\R$ write $\|\phi\|_1=\sum_u|\phi(u)|$, $\chi_I(u)=(-1)^{\sum_{i\in I}u_i}$ and $\hat\phi(I)=\sum_u\phi(u)\chi_I(u)$ for $I\subseteq[n]$.

\begin{lemma}\label{lem:bias}
Every real polynomial $P$ on $\{0,1\}^n$ of degree less than $d$ with $|P(u)|\le1$ for all $u$ satisfies $\min_ug(u)P(u)\le2^{-d}$.
\end{lemma}

\begin{proof}
Suppose $\eta=\min_ug(u)P(u)>0$. We build $u^{(0)}=0,u^{(1)},\dots,u^{(d)}$ such that $u^{(e)}$ agrees with $u^{(e-1)}$ outside block $e$, is $0$ on the blocks after $e$, and satisfies $(-1)^eP(u^{(e)})\ge2^e\eta$. For $e=0$, $P(0)=g(0)P(0)\ge\eta$. Given $u^{(e-1)}$, let $\Delta=|P(u^{(e-1)})|\ge2^{e-1}\eta>0$; the sign of $P(u^{(e-1)})$ is $(-1)^{e-1}$. For $\tau\in\{0,\dots,H\}$ let $Q(\tau)$ be the average of $P$ over the inputs that agree with $u^{(e-1)}$ outside block $e$ and have exactly $\tau$ ones in block $e$. A monomial using $a$ coordinates of block $e$ averages to a constant times $\tau(\tau-1)\cdots(\tau-a+1)/(H(H-1)\cdots(H-a+1))$, so $Q$ extends to a real polynomial in $\tau$ of degree less than $d$. $Q(0)=P(u^{(e-1)})$. For $\tau\ge1$ every input in the average has last active block $e$, so $(-1)^eP\ge\eta>0$ on each of them and $(-1)^eQ(\tau)>0$.

We claim $|Q(\tau)|>2\Delta$ for some $\tau\in\{1,\dots,H\}$. If not, $|Q(\tau)|\le2\Delta$ at every integer $\tau\in[0,H]$. Let $\bar Q=\max_{\tau\in[0,H]}|Q(\tau)|$ over the real interval. Markov's inequality $\max_{[-1,1]}|p'|\le D^2\max_{[-1,1]}|p|$ for real polynomials $p$ of degree at most $D$~\cite[Theorem~5.1.8]{BE95}, rescaled to $[0,H]$, gives $|Q'|\le2(d-1)^2\bar Q/H\le\bar Q/3$ on $[0,H]$. Every point of $[0,H]$ is within $1/2$ of an integer in $[0,H]$, so $\bar Q\le2\Delta+\bar Q/6$, that is $\bar Q\le12\Delta/5$, and $|Q(1)-Q(0)|\le\bar Q/3\le4\Delta/5<\Delta$. But $Q(0)$ and $Q(1)$ have opposite signs and $|Q(0)|=\Delta$, so $|Q(1)-Q(0)|\ge\Delta$, a contradiction.

So some $\tau\ge1$ has $(-1)^eQ(\tau)>2\Delta$. Since $(-1)^eP>0$ on every input of that average, one of them, $u^{(e)}$, has $(-1)^eP(u^{(e)})>2\Delta\ge2^e\eta$. After $d$ steps, $1\ge|P(u^{(d)})|\ge2^d\eta$.
\end{proof}

\begin{lemma}\label{lem:dual}
Let $\delta=2^{-d}$. There are a probability distribution $\mu$ on $\{0,1\}^n$ and $\nu:\{0,1\}^n\to\R$ with $\|\nu\|_1\le\delta$ such that $\psi=\mu g-\nu$ satisfies $\hat\psi(I)=0$ for every $|I|<d$, and $\|\psi\|_1\le1+\delta$.
\end{lemma}

\begin{proof}
Let $V$ be the space of real polynomials on $\{0,1\}^n$ of degree less than $d$, $K=\{(g(u)P(u))_u:\ P\in V,\ \max_u|P(u)|\le1\}$ and $O=\{c\in\R^{\{0,1\}^n}:\ c_u>\delta\text{ for all }u\}$. By Lemma~\ref{lem:bias}, $K\cap O=\emptyset$. Both sets are convex, so some nonzero vector $\mu$ and real $\alpha$ satisfy $\langle\mu,c\rangle\le\alpha\le\langle\mu,o\rangle$ for all $c\in K$ and $o\in O$. Since $O$ contains $(\delta+\epsilon)\one+\tau e_u$ for all $\epsilon,\tau>0$ and every $u$, $\mu\ge0$; scale it to a probability distribution. Then $\alpha\le\inf_{o\in O}\langle\mu,o\rangle=\delta$, so $\sum_u\mu(u)g(u)P(u)\le\delta$ for every $P\in V$ with $\max|P|\le1$, and by $P\mapsto-P$ its absolute value is at most $\delta$. So the functional $P\mapsto\sum_u\mu(u)g(u)P(u)$ on $V$ has norm at most $\delta$ for the maximum norm. By the Hahn--Banach theorem it extends to all functions on $\{0,1\}^n$ with the same norm; the dual of the maximum norm is $\|\cdot\|_1$, so the extension is $P\mapsto\sum_u\nu(u)P(u)$ with $\|\nu\|_1\le\delta$. Then $\psi=\mu g-\nu$ is orthogonal to $V$, which contains every $\chi_I$ with $|I|<d$, and $\|\psi\|_1\le1+\delta$.
\end{proof}

\paragraph{The pattern matrix.} Let $X'=\{0,1\}^{2n}$, with $x'=(x'_{i,0},x'_{i,1})_{i\le n}$, and $Y'=\{0,1\}^n\times\{0,1\}^n$, with $y'=(s,w)$. Put $u(x',y')_i=x'_{i,s_i}\oplus w_i$. In words, Bob's $s_i$ selects one of Alice's two bits for coordinate $i$ and his $w_i$ may flip it; for $n=1$ the matrix has rows $x'\in\{0,1\}^2$, columns $(s,w)\in\{0,1\}^2$, and entry $\phi(x'_{1,s}\oplus w)$. The matrix $[\phi(u(x',y'))]$ is the $(2n,n,\phi)$-pattern matrix of Sherstov~\cite[Definition~4.1]{She09}. For $\phi:\{0,1\}^n\to\R$ let $\Phi[x',y']=2^n\phi(u(x',y'))/(|X'||Y'|)$. For uniform $x'$ and $y'$, $u$ is uniform on $\{0,1\}^n$, so $\sum_{x',y'}|\Phi[x',y']|=\|\phi\|_1$.

\begin{lemma}\label{lem:pattern}
If $\hat\phi(I)=0$ for every $|I|<d$, then $\|\Phi\|\le2^{-d/2}\max_I|\hat\phi(I)|/\sqrt{|X'||Y'|}$.
\end{lemma}

This is a case of Sherstov's formula for the singular values of a pattern matrix~\cite[Theorem~4.3]{She09}; we include the short proof in our normalization.

\begin{proof}
$\phi(u)=2^{-n}\sum_{I}\hat\phi(I)\chi_I(u)$, and
\[
\chi_I(u(x',y'))=\sum_{a\in\{0,1\}^I}\rho_{I,a}(x')\,\kappa_{I,a}(y'),
\]
where $\rho_{I,a}(x')=\prod_{i\in I}(-1)^{x'_{i,a_i}}$ and $\kappa_{I,a}(s,w)=[s|_I=a]\prod_{i\in I}(-1)^{w_i}$.
The vectors $\rho_{I,a}$ are distinct characters of $x'$ for distinct pairs $(I,a)$, hence orthogonal, with $\|\rho_{I,a}\|^2=|X'|$. The vectors $\kappa_{I,a}$ are orthogonal: for equal $I$ and $a\ne a'$ their supports are disjoint, and for $I\ne I'$ the sum over $w$ of $\prod_{i\in I\triangle I'}(-1)^{w_i}$ vanishes; $\|\kappa_{I,a}\|^2=2^{n-|I|}2^n=|Y'|2^{-|I|}$. So $\Phi=\frac{1}{|X'||Y'|}\sum_{|I|\ge d}\hat\phi(I)\sum_a\rho_{I,a}\kappa_{I,a}^\top$ is a sum of rank-one terms with pairwise orthogonal left vectors and pairwise orthogonal right vectors, and its nonzero singular values are among the numbers $|\hat\phi(I)|\sqrt{|X'|}\sqrt{|Y'|2^{-|I|}}/(|X'||Y'|)$ with $|I|\ge d$.
\end{proof}

\begin{proposition}\label{prop:witness}
Let $k\ge48$ and $d=\lfloor(k/48)^{1/3}\rfloor$, and let $F_k=(-1)^{f_k}$ on $\{0,1\}^k\times\{0,1\}^k$.
\begin{enumerate}[(a)]
\item There is a probability distribution $\pi$ on $\{0,1\}^k\times\{0,1\}^k$ with $|\sum_{z\in E}\pi(z)F_k(z)|\le2.21\cdot2^{-d/2}$ for every blocky set $E$.
\item $\mc(F_k)\ge2^{d/2}/2.21$. In particular, every real combination $\sum_j\beta_j\one_{E_j}$ of indicators of blocky sets (for example rectangles) with $F_k\circ\sum_j\beta_j\one_{E_j}\ge1$ entrywise has $\sum_j|\beta_j|\ge2^{d/2}/2.21$.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $\mu,\nu,\psi$ from Lemma~\ref{lem:dual} and let $\Psi,\Pi,\Xi$ be the matrices on $X'\times Y'$ obtained as above from $\psi$, $\mu g$ and $\nu$. Then $|\Pi|$ is a probability distribution on $X'\times Y'$, $\Pi$ has the sign of $g(u(x',y'))$ wherever it is nonzero, $\Pi=\Psi+\Xi$, $\sum|\Xi|=\|\nu\|_1\le\delta$, and $\|\Psi\|\le(1+\delta)2^{-d/2}/\sqrt{|X'||Y'|}$ by Lemma~\ref{lem:pattern}, since $|\hat\psi(I)|\le\|\psi\|_1\le1+\delta$. For a blocky $E\subseteq X'\times Y'$, Lemma~\ref{lem:gamma}(v) gives $|\sum_E\Pi|\le(1+\delta)2^{-d/2}+\delta=2^{-d/2}(1+2^{-d}+2^{-d/2})\le(1+\tfrac12+2^{-1/2})2^{-d/2}\le2.21\cdot2^{-d/2}$, as $d\ge1$. For $G$ with $G[x',y']\,g(u(x',y'))\ge1$ everywhere, Lemma~\ref{lem:gamma}(iv),(v) give
\[
1\le\langle\Pi,G\rangle=\langle\Psi,G\rangle+\langle\Xi,G\rangle\le\gt(G)(1+\delta)2^{-d/2}+\delta\max|G|\le2.21\cdot2^{-d/2}\gt(G).
\]

\emph{Embedding.} We map $x'\mapsto x\in\{0,1\}^k$ and $y'\mapsto y\in\{0,1\}^k$ so that $F_k(x,y)=g(u(x',y'))$. Give the outer coordinate $i\in[n]$ the eight positions $8(i-1)+1,\dots,8i$, and let $e(i)$ be its block. Among these eight positions choose the four, $p_{i,0,0},p_{i,0,1},p_{i,1,0},p_{i,1,1}$, whose index has the parity of $e(i)$. Set $x_{p_{i,b,0}}=x'_{i,b}$, $x_{p_{i,b,1}}=1-x'_{i,b}$ and $y_{p_{i,s_i,w_i}}=1$; all other coordinates of $x$ and $y$ are $0$, including every position above $8n$. A position $p$ has $x_p=y_p=1$ only if $p=p_{i,s_i,w_i}$ for some $i$, and then exactly when $x'_{i,s_i}\oplus w_i=1$, that is when $u_i=1$. So if $u\ne0$, the last common one of $x$ and $y$ lies among the positions of the last $i$ with $u_i=1$, at an index with the parity of $e(i)$, the last active block of $u$; then $F_k(x,y)=(-1)^{e(i)}=g(u)$. If $u=0$ there is no common one and $F_k(x,y)=1=g(0)$. This needs $8n=8\cdot6d^2\cdot d=48d^3\le k$ positions; this is where the constant $48$ comes from (eight positions per outer coordinate, $d$ blocks of $6d^2$ coordinates).

Let $\pi$ be the image of $|\Pi|$. A blocky set of $\{0,1\}^k\times\{0,1\}^k$ pulls back to a blocky set of $X'\times Y'$ (preimages of disjoint sets are disjoint), which gives~(a). For~(b), a matrix $G$ on $\{0,1\}^k\times\{0,1\}^k$ with $F_k\circ G\ge1$ pulls back to a matrix with $G'[x',y']\,g(u(x',y'))\ge1$ and $\gt(G')\le\gt(G)$ (reuse the vectors of the images), so $\gt(G)\ge2^{d/2}/2.21$. The last claim follows from Lemma~\ref{lem:gamma}(i),(iii).
\end{proof}

Taking for $E_j$ the rectangles $\{x_i=1\ \forall i\in I\}\times\{y_i=1\ \forall i\in I\}$, part~(b) also says that every real polynomial $p(v)=\sum_I\beta_I\prod_{i\in I}v_i$ on $\{0,1\}^k$ with $(-1)^{(\max\{i:v_i=1\})\bmod2}\,p(v)\ge1$ for $v\ne0$ and $p(0)\ge1$ has $\sum_I|\beta_I|\ge2^{d/2}/2.21$: substitute $v_i=x_iy_i$. With Lemma~\ref{lem:poly}, whose monomials have no negated variables, the least such weight for the worst list over $k$ variables is $2^{\Theta(k^{1/3})}$.

\section{Remaining proofs}\label{app:other}

\begin{proof}[Proof of Lemma~\ref{lem:rank}]
(1) A tree of rank $\rho$ has at least $2^\rho$ leaves: if both children have rank $\rho-1$ each has at least $2^{\rho-1}$; otherwise one child has rank $\rho$. (2) Every node of rank $\rho$ has a leaf at depth at most $\rho$ below it: an internal node of rank $\rho\ge1$ has a child of rank at most $\rho-1$ (the smaller child if the ranks differ, either child if they are equal), and induct. (3) The rank of a node is a nondecreasing function of the ranks of its children. Now let the tree have rank $r$ and at least two leaves, take a leaf $\mathfrak l$ at depth at most $r$, and let the first item be ``the conjunction of the literals on the path to $\mathfrak l$, output the label of $\mathfrak l$''. Replace the parent of $\mathfrak l$ by the subtree of the sibling of $\mathfrak l$. An input that does not satisfy the path to $\mathfrak l$ either does not reach the parent of $\mathfrak l$, or reaches it and continues into the sibling's subtree; in both cases the new tree gives it the same output as the old one. By~(3), and because the sibling's rank is at most the parent's, no rank increases. Repeat with the new tree until one leaf remains, which becomes the default; this takes $S-1$ steps.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trees}(b)]
Let the tree have $S$ leaves and rank $r$. A single leaf computes a constant, so $S\ge2$ and $r\ge1$. If $S\ge N^3$ there is nothing to prove. Otherwise $r\le\log_2S<3\log_2N\le(N-52)/16$ for $N\ge512$ (the function $(N-52)/16-3\log_2N$ is increasing for $N\ge70$ and is positive at $N=512$), so $N\ge16r+52$. Lemma~\ref{lem:rank} gives an $r$-decision list of $S-1$ items whose literals are exact threshold queries or their negations, and part~(a) gives $S-1\ge N^3/(1832(2r+6.42)^2)\ge N^3/(1832(6\log_2N+6.42)^2)$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ethr}]
(i) Let $C=\{z:\langle w,z\rangle=t\}$. If $C$ is empty or the whole cube, use $w=0$ with $t=1$ or $t=0$. Otherwise let $V\subseteq\R^{n+1}$ be the solution space of the equations $\langle w',z\rangle-t'=0$, $z\in C$, in the unknowns $(w',t')$. These equations have integer coefficients, so $V$ has a basis $\beta_1,\dots,\beta_p$ of rational vectors. For each $z\notin C$ in the cube, $\ell_z(w',t')=\langle w',z\rangle-t'$ is a linear form on $V$ that is nonzero at $(w,t)\in V$, so $c\mapsto\ell_z(\sum_jc_j\beta_j)$ is a nonzero linear form on $\R^p$. A product of finitely many nonzero polynomials does not vanish on all of $\Z^p$, so some integer $c$ makes every $\ell_z$ nonzero; then $(w',t')=\sum_jc_j\beta_j$ is rational, and clearing denominators gives integer $(w',t')$ with $C=\{z:\langle w',z\rangle=t'\}$; the form is not zero, because some $z\notin C$ has $\ell_z(w',t')\ne0$. (ii) By~(i) take integer forms $\langle w,z\rangle=t$ for $C$ and $\langle w',z'\rangle=t'$ for $C'$, and an integer $K>\max_{z'}|\langle w',z'\rangle-t'|$. Then $K(\langle w,z\rangle-t)+(\langle w',z'\rangle-t')=0$ if and only if both brackets vanish: if the first is a nonzero integer, the first term has absolute value at least $K$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:union}]
$\IP_N$ is the sum of the block inner products. For one block, the row $x^{(j)}=0$ has $2^b$ zeros of $\IP_b$, and each of the $2^b-1$ nonzero rows has $2^{b-1}$, for $2^b+(2^b-1)2^{b-1}=2^{2b-1}+2^{b-1}$ zeros. The ones of $\IP_b$ on block $j$ are the union over nonzero $\xi\in\{0,1\}^b$ of the rectangles $\{x^{(j)}=\xi\}\times\{y:\langle\xi,y^{(j)}\rangle=1\}$. Since the inner-product bias of $X\times Y$ is $2^N$, the union of these $(N/b)(2^b-1)$ rectangles has bias $2^N-|\mathcal S_b|$, of absolute value at least $4^N2^{-N/b}-2^N$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
Let $n=3\lceil N/3\rceil$. $\IP_n$ is the XOR of $\lceil N/3\rceil$ copies of $\IP_3$ on disjoint variables, so the product construction, applied $\lceil N/3\rceil-1$ times to the list for $\IP_3$ in Section~\ref{sec:upper}, gives an exact threshold list for $\IP_n$ with $5^{\lceil N/3\rceil}-1$ queries, all firing on equality. Setting $x_i=y_i=0$ for $N<i\le n$ turns it into a list for $\IP_N$, each query still an exact threshold query. Weights are integers by Lemma~\ref{lem:ethr}. Finally $\lceil N/3\rceil\le N/3+2/3$, $\log_25/3<0.774$ and $(2/3)\log_25<1.548$.
\end{proof}

\paragraph{An example of the product (Section~\ref{sec:upper}).} $\IP_2=\IP_1\oplus\IP_1$ with the one-query lists $[x_1+y_1=2]$ and $[x_2+y_2=2]$ (output $1$, default $0$) gives the list $[x_1+y_1=2]\cap[x_2+y_2=2]\mapsto0$, $[x_1+y_1=2]\mapsto1$, $[x_2+y_2=2]\mapsto1$, default $0$ (so the outputs of a product need not all be $1$); the first query is the exact threshold query $3(x_1+y_1-2)+(x_2+y_2-2)=0$.

\paragraph{Comparison with Amano's circuits.} Amano obtains circuits of a threshold gate over $O(8^{N/4})=O(1.682^N)$ exact threshold gates computing $\IP_N$~\cite[Theorem~4]{Ama20}. A list of $k$ exact threshold queries is such a circuit with $k$ gates (the $i$th query gets weight $\pm2^{k-i}$), so for those circuits Proposition~\ref{prop:upper} ($5^{1/3}<1.710$) is weaker. His representation of $\IP_2$~\cite[Section~3]{Ama20} by the sets $[x_1+x_2+y_1+y_2=1]$ and $[x_1-x_2+y_1-y_2=0]$, which partition the zeros of $\IP_2$, is a two-query list for $\IP_2$, and the product construction turns it into $3^{N/2}-1$ queries for even $N$.

\section*{Status}

This is version 2 (December 2026) of a record on the preprint server Hexagon (hexagonmath.org), whose identifier is hexagon:2612.03622. Version 1, hexagon:2612.03622v1, was posted on 17 December 2026. Version 2 sharpens the constants of the margin bound and of the bounds that follow from it, with the same proofs: Lemma~\ref{lem:poly} uses block weights $3^{B+1-e}$ and the norm bound $\|T_j(1-2\zeta)\|_1\le(3+\sqrt{10})^j$; Theorem~\ref{thm:margin} reads $\log_2\mc(F)\le7.14k/m^2+\lambda m$ with $\lambda=5.25+2\log_2(1+\Gamma)$ (version 1: $16k/m^2+\lambda m+1$ with $\lambda=6.62+2\log_2(1+\Gamma)$), and $14k^{1/3}+8$ for blocky queries (version 1: $25k^{1/3}+10$); Theorem~\ref{thm:main} reads $((N-16)/28)^3$ for $N\ge16$ and $N^3/(2\cdot10^5)$ for $N\ge32$ (version 1: $((N-20)/50)^3$ and $N^3/10^6$); Corollary~\ref{cor:gamma} drops the hypothesis $L_F\ge16$ and reads $L_F^3/(229\lambda^2)$ (version 1: $L_F^3/(1024\lambda^2)$); Appendix~\ref{app:sharp} uses blocks of length $6d^2$, so Theorem~\ref{thm:sharp}, Corollary~\ref{cor:cap} and Proposition~\ref{prop:witness} hold with $48$ and $2.21$ in place of $128$ and $3$; Theorem~\ref{thm:trees} reads $N^3/(1832(2r+6.42)^2)$ for $N\ge16r+52$, and $1+N^3/(1832(6\log_2N+6.42)^2)$ (version 1: $8192$, $8.62$, $N\ge16r+80$). Remark~\ref{rem:majxor} gives its ceiling with the new constants and adds the ceiling of the full form of Theorem~\ref{thm:margin}. No machine-checked formal proof accompanies this version. Corrections are posted as new versions of this Hexagon record.

\section*{AI use statement}

AI systems are not authors. The author directed the work and is responsible for this note. The results, proofs and text were produced by AI models. Claude Fable 5.2 (Anthropic) found the transfer from decision lists to margin complexity and the cubic bound up to logarithmic factors; an OpenAI model, run through the Codex command-line tool, found the polynomial of Lemma~\ref{lem:poly} and the proof in Appendix~\ref{app:sharp}; Claude Opus 5.5 (Anthropic) removed the logarithmic factors, proved Theorem~\ref{thm:trees} and Proposition~\ref{prop:upper}, and wrote the note. Separate Claude and Codex instances re-derived the proofs and recomputed the explicit lists; their corrections were applied. Claude Sonnet 5.5 (Anthropic) instances searched the literature, read the note for readability and checked its statements against the sources. A Google Gemini model read the first version as a referee; each point it raised was checked at its line, none was an error in a statement or proof, and its sharper constants, re-derived and recomputed by Claude Opus 5.5, are used in this version. These checks are not peer review.

\end{document}